\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,graphicx}
\usepackage[a4paper,textwidth=159mm,top=20mm,bottom=18mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\pdftrailerid{}
\hypersetup{pdftitle={Quartic growth for first variations given by one moving residue},pdfauthor={Haibo Lu}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\res}{\operatorname{res}}
\numberwithin{equation}{section}
\title[First variations given by one moving residue]{Quartic growth for first variations\\ given by one moving residue}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{6 December 2026}
\begin{document}
\begin{abstract}
Consider the first-return variation \(M\) of an analytic family of planar
polynomial fields on a compact regular energy interval \(I\) of an unperturbed
period annulus. On an open interval containing \(I\), suppose \(M\not\equiv0\) is a positive analytic
multiple of \(\re(\mu R(h))-c\), with fixed \(\mu\in\C\setminus\{0\},\ c\in\R\).
Here \(R(h)\ne0\) is the residue on \(H=h\) of a fixed rational one-form at
an analytically varying transverse denominator zero. Total degrees in \(X,Y\)
are at most \(D\) for the field, numerator coefficients and denominator, and
\(D+1\) for the polynomial first integral \(H\). We prove that the supremum
of the zero count of \(M\) on \(I\), with multiplicity, has order \(D^4\).
Distinct first-return fixed points have the same order after taking the
limsup as the perturbation decreases to zero in each family, then the
supremum. We count complex intersections for the upper bound. For the lower
bound we lift a shifted numerator and denominator so that each oval encloses
one pole with an oscillating residue.
\end{abstract}
\maketitle

\section{An exact first variation}

The Hilbert number \(\mathcal H(D)\) counts isolated periodic orbits of
real planar polynomial fields of degree at most \(D\), taking the supremum
over fields and allowing any arrangement. Li, Chan and Chung corrected Christopher
and Lloyd's replication count \cite[Theorem~3.4]{CL}. Their lower bound
has order \(D^2\log D\) at \(D=2^k-1\), hence for all large \(D\) by
monotonicity \cite[§3, Proposition~5]{LCC}. Itenberg and Shustin obtained
this order by gluing polynomial fields \cite[Theorem~2.1]{IS}. Qin and
Sun's preprint gives a lower bound of order \(D^2(\log D)^2\) from one perturbation on a
grid of period annuli \cite[Corollary~1.2]{QS}.

For a single nest, Otrokov obtained quadratically many cycles
near a single focus \cite[§3, Theorem~4]{Otr}. For a real ultra-Morse
Hamiltonian of degree \(D+1\ge3\), Ilyashenko showed how to prescribe
\(D(D+1)/2-1\) regular ovals of one family and produce a cycle arbitrarily
near each by a perturbation of degree at most \(D\) \cite[Corollary~7.1]{Ily}.
For odd \(D\ge3\), De Maesschalck and Torregrosa obtained at least
\((D-1)^2/2\) isolated periodic orbits around the only equilibrium
by slowing the motion along circles near an algebraic curve
\cite[Theorem~1 and (3)]{DMT}. Preprints by Lundberg, by Lu, Ni and Wu,
and by Lu give quartic lower bounds for a single hyperbolic nest
\cite{Lundberg,LNW,LuEdge}.

On a period annulus the first variation of the return map is a function
of the energy. For a polynomial Hamiltonian of degree at most \(D+1\)
and a polynomial one-form of degree at most \(D\), Binyamini, Novikov and
Yakovenko bound the total vanishing order of the integrals over nonsingular
real ovals by a double exponential in \(D\) \cite[§1.2, Theorem~2]{BNY}.
For \(H=y^2/2+x^{D+1}/(D+1)\), odd \(D\), and perturbations \((0,yQ)\)
with \(\deg Q\le D-1\), Li, Li, Llibre and Zhang give the exact maximum
\((D+1)(D+3)/8-1\) of zeros with multiplicity. They realize that many
cycle families from arbitrarily prescribed periodic orbits of the annulus
\cite[p.~444, Theorem]{LLLZ}.

For the circular flow \(\dot z=\ii zV\) with \(V=\prod_j|z-a_j|^2\),
the first-variation integral of a polynomial perturbation has weight \(1/V\).
For distinct nonzero \(a_j\) on a line through the origin,
Gasull, Prohens and Torregrosa compute the first variation on the innermost
annulus by the Poisson kernel \cite{GPT}. For speed zeros at
distinct radii, P\'erez-Gonz\'alez and Torregrosa obtain a rational function of
the squared radius on each regular annulus \cite[Theorem~1 and (4)--(6)]{PGT}.
Suppose now that the first variation is determined by a residue at a point
moving along an algebraic branch with the energy. How often can the real
part of the residue cross a fixed level as the degree grows?

We measure physical degree by total degree in the plane coordinates \(X,Y\).

\begin{definition}\label{def:class}
Fix \(D\ge1\). Take a real analytic one-parameter family \(X_\epsilon\) of
real polynomial fields of total degree at most \(D\). Let \(H\) be a real
polynomial first integral of \(X_0\), of degree \(k\le D+1\). Fix a
connected period annulus on which \(X_0\ne0\), foliated by regular
ovals of \(H\). Use energy \(h=H\) on a real analytic transverse section
meeting each oval once. Write \(\Pi_\epsilon\) for its first return and
\[
 M(h)=\left.\partial_\epsilon(\Pi_\epsilon(h)-h)\right|_{\epsilon=0}.
\]
Fix a compact interval \(I\) of positive length in the interior of this energy range. An
\emph{exact one-residue representation} on \(I\) consists of fixed complex
polynomials \(P,Q,S\) of physical total degrees at most \(D\),
\(p=\deg S\ge1\), and one analytic marking \(z(h)\in\C^2\) on a connected
open interval containing \(I\), such that
\begin{gather}
 S(z(h))=0,\qquad H(z(h))=h,\qquad
 V(z(h))\ne0,\quad V=S_XH_Y-S_YH_X, \label{eq:mark}\\
 M(h)=u(h)\left(\re\left(\mu\,\res_{z(h)}
       \left.\frac{P\,\dd X+Q\,\dd Y}{S}\right|_{H=h}\right)-c\right).
 \label{eq:exact}
\end{gather}
On that same open interval \(\mu\in\C\setminus\{0\}\) and \(c\in\R\)
are constant, \(u\) is positive real analytic, and \(M\) is not identically
zero. By \eqref{eq:mark}, \(S|_{H=h}\) has a simple zero at the marking.
The differential has at most a simple pole there, removable when its residue
\(R(h)\) vanishes. Call the representation \emph{genuine} if \(R(h)\ne0\)
throughout the open interval. The zeros of \(M\) satisfy \(\re(\mu R(h))=c\).
\end{definition}

In \eqref{eq:exact} the positive factor \(u\) preserves signs and orders of vanishing.
In §5 integration around the sole enclosed pole gives \(M=2\pi\re(\mu R)\) on each oval.
Let \(Z(D)\) be the supremum of the number of zeros of \(M\) in \(I\),
with multiplicities, over genuine representations in Definition~\ref{def:class}. Let \(C(D)\) be
the supremum over the same data of
\(\limsup_{\epsilon\downarrow0}\#\{h\in I:\Pi_\epsilon(h)=h\}\),
counting distinct fixed points.

\begin{theorem}\label{th:main}
For absolute \(c_0>0\) and all sufficiently large integers \(D\),
\[
 c_0D^4\ \le\ C(D)\ \le\ Z(D)\ \le\ 4D^3(D+1).
\]
The lower bound is attained in order by simple zeros on one interval.
There the entire physical first variation is the imaginary part of a contour
integral with exactly one enclosed simple pole, with \(u=2\pi\) and
\(c=0\) in \eqref{eq:exact}. One polynomial family with rational
coefficients, of exact degree \(D\) for \(\epsilon\ne0\), yields all the
corresponding nested hyperbolic cycles for every sufficiently small
positive \(\epsilon\). The same bounds hold if removable marked points
are allowed in the two suprema.
\end{theorem}

For the upper bound we pair the mark with its conjugate at the same energy.
For a real marking the pair lies on the diagonal, where the plane-curve bound
is quadratic. Evaluating the numerator one-form and \(\dd S\) on the fiber
tangent gives a quotient of polynomials. A zero of \(M\) then has its
order as intersection multiplicity with a level hypersurface. Gavrilov and
Movasati bound the zeros of \(g(w_1)-g(w_2)\) on inverse branches
\(f(w_1)=f(w_2)=h\) by intersecting the two divided-difference curves
\cite[Theorem~1]{GM}. The formal difference of the points is a simple
zero-cycle. In its deformation problem Bravo et al. count zeros
of the first coefficient in the perturbation parameter and zeros of the full
displacement \cite[§1.1]{BMNP}. Here the points lie on plane energy curves
and the displacement is that of the first return.

In Lundberg's circular example the Poisson integral before regularization
is a positive multiple of \(\re(a(h)^{4m})\) with \(4m^2\) simple zeros on \(1<h<3\)
\cite[Example~2, (5)]{Lundberg}. In Cauchy form we write \(a(h)^{4m}\) as the residue of
\(z^{4m}\dd z/(z-a(H))\) at \(z=a(h)\) on \(H=h\), \(z=X+\ii Y\).
Lundberg's quartic model mean equals \(\re[(e^{\ii\pi/4}(1-a))^{2m^2}]\)
at the sole unit-disk root \(a\) of \(F_0(z)+hF_1(z)\). Each of \(m^2\)
traversals of \([-\pi/4,\pi/4]\) by \(\arg(1-a)\) spans \(m^2\) cosine
half-periods. Transport to sheared ovals preserves the normalized mean.
Polynomial approximation and positive regularization preserve endpoint
signs. For \(m\ge2\) a small regular-value shift gives simple zeros and at
least \(m^4\) simultaneous nested hyperbolic cycles about the only equilibrium
in degree at most \(12m\)
\cite[Theorem~1, Lemma~5 and §3]{Lundberg}.

Lu, Ni and Wu prescribe independent boundary values on a sheared rectangle's
curved sides. Their auxiliary contour can enclose a conjugate pair and a real root.
They obtain at least \(D^4/8{,}128{,}512+O(D^3)\) nested hyperbolic cycles
from regular ovals in exact degree \(D\ge78\)
\cite[Theorem~1.1, Lemmas~2.1, 3.1 and §4]{LNW}.
In Lu's lens different poles dominate the auxiliary sum on different
parameter intervals. The arc approximates the truncated integral. The
oppositely oriented chord compensates for the common polynomial from truncation
to \(C^1\) accuracy. The nest bound is \(0.0067108967\ldots\,D^4+O(D^3)\)
in exact degree \(D\ge12\). Each cycle surrounds the same single equilibrium.
Globally positive speed gives exactly two further equilibria, both exterior
saddles \cite[Theorem~1.1 and §§2, 4]{LuEdge}. In our family the
first variation satisfies \eqref{eq:exact} on every final oval, as required
for the upper bound.

In our construction one branch makes order \(D^2\) angular excursions,
and a power of order \(D^2\) supplies as many crossings per excursion.
In \(Z=X+\ii(Y-X^b)\) the real ovals of \(H=|Z|^2\) are circles.
On \(|Z|=1\) we multiply numerator \(A\) and denominator \(B\) of
\(A\,\dd Z/B\) by \(Z^{-m}\), preserving their quotient.
For \(b=\lfloor D/14\rfloor,\ m=b^2\), the lifted polynomials have degree
\(O(b)\) in \(X,Y\) after energy substitution. Adjoining \(Z=0,\infty\)
to each nearby affine fiber \(\C^*\) gives a sphere. The differential is
holomorphic at the disk center \(0\), and its sole enclosed pole gives \(M\).
The nest gives a lower bound for \(\mathcal H(D)\). For \(Z(D),C(D)\) the
exponent is sharp and the optimal coefficient remains open.

Section~2 counts zeros on the curve of marked pairs. Section~5 combines the
lift of §3 with the inverse branch of §4. Section~6 certifies a cycle at degree
24. Section~7 examines the zeros and poles after adding a positive constant to the speed.

\section{Zeros of the first variation and fixed points of the return map}

We first count the zeros of \(M\) with multiplicity, then use those
multiplicities to bound nearby fixed points. Replacing \((P,Q)\) by
\((\mu P,\mu Q)\) preserves their degrees. With this normalization the
residue at \(z(h)\) in \eqref{eq:mark} is \(U/V\), where \(U=PH_Y-QH_X\).
Indeed, applying the numerator and \(\dd S\) to the fiber tangent
\((H_Y,-H_X)\) gives \(U\) and \(V\). With \(d_0=\max(\deg P,\deg Q)\),
both have degree at most \(r=\max(d_0+k-1,p+k-2)\).
Throughout, \(F^\#\) denotes conjugation of polynomial coefficients.

\begin{proposition}\label{pr:count}
With the data of Definition~\ref{def:class} and \(r\) as above,
the isolated real zeros of \(M\) on the interval of representation have
total order at most \(2p^2kr\), in particular on \(I\).
The same bound holds for the number of subintervals of \(I\) with
pairwise disjoint interiors on whose endpoints \(M\) has strictly opposite signs.
\end{proposition}
\begin{proof}
In independent complex planes with coordinates \(z,z'\), consider the intersection
\begin{align}
 &S(z)=0,\qquad S^\#(z')=0,\qquad H(z)-H(z')=0,\nonumber\\
 &L(z,z'):=U(z)V^\#(z')+V(z)U^\#(z')-2cV(z)V^\#(z')=0 .\label{eq:level}
\end{align}
At \((z(h),\overline{z(h)})\), \((S,H)\) and \((S^\#,H)\) are local
coordinate systems in their respective planes. The first three equations
therefore cut out a smooth complex curve in \(\C^4\), parametrized by the
common complex energy \(h\), with \(z'=\overline{z(\bar h)}\).
On this germ \(L(z,z')\) equals the holomorphic extension of
\(M/u\) times the nonvanishing factor \(2VV^\#\). Hence the local
intersection multiplicity equals the order of the zero in \(h\).

In \(\mathbb P^4\) the homogenizations of the first two equations
involve disjoint pairs of variables apart from the common homogenizing
variable \(W\). Any common factor would depend only on \(W\), and neither
polynomial is divisible by \(W\). Their intersection is therefore a surface
of degree \(p^2\), counted with multiplicities. At a marked pair the
Jacobian of the first two equations has rank two, and that of the first
three has rank three. Thus the surface and curve are smooth
of multiplicity one there. Surface components contained in the third
hypersurface miss every marked pair. Cutting the remaining components gives
curves of total degree at most \(p^2k\). At a counted point \(L(z,z')\)
has an isolated zero on the unique curve germ.
Discard components contained in \(L=0\). Since \(\deg L\le 2r\), each
remaining degree-\(d\) projective curve meets the homogenized hypersurface
\(L=0\) in degree at most \(2rd\), including multiplicities and points at
infinity \cite[§8.4, Proposition~8.4, p.~145, formula~(2)]{Fulton}. Distinct energies give
distinct marked pairs since \(H(z(h))=h\). The intermediate value theorem gives a zero
in the interior of each sign-changing subinterval.
\end{proof}

For a real marking set \(z'=z\) in \eqref{eq:level}. The polynomial
\(L(z,z)=UV^\#+VU^\#-2cVV^\#\) has degree at most \(2r\).
At the mark \(V(z(h))\ne0\), so \(H\) is a local coordinate on \(S=0\).
Discarding components contained in \(L(z,z)=0\) bounds the total multiplicity by \(2pr\).

To pass from \(Z(D)\) to actual fixed points, fix the family and \(I\).
The displacement \(\Delta(h,\epsilon)=\Pi_\epsilon(h)-h\)
is real analytic near \(I\times\{0\}\) by analytic flow dependence and
transversality. Local return maps agree on real overlaps by uniqueness
of the flow, so their holomorphic germs agree there as well.
Since \(\Delta(h,0)=0\), \(\Delta/\epsilon\) extends at \(\epsilon=0\)
with value \(M\). Choose disjoint small complex disks about all real
zeros on \(I\), including endpoint zeros, inside holomorphic charts
on which the extended quotient converges uniformly to \(M\). Each disk
contains just its central zero of \(M\) and has zero-free boundary.
Rouch\'e's theorem bounds the number of perturbed zeros there by its
multiplicity. On the remaining real compact set the minimum of \(|M|\)
is positive. The resulting bound holds for \(0<\epsilon<\epsilon_0\) with
\(\epsilon_0\) depending on the family and interval. Thus \(C(D)\le Z(D)\).
Since \(r\le2D\), Proposition~\ref{pr:count} gives
the upper bound in Theorem~\ref{th:main} even when \(R(h)=0\), since
\(2VV^\#\ne0\) at the mark. Real \(C^1\) convergence alone allows extra
zeros near a multiple zero. For instance \(x^2+j^{-3}\sin(j^2x)\to x^2\) in
real \(C^1[-1,1]\), yet on \(|x|<j^{-3/2}/2\) the alternating extrema
of the sine give arbitrarily many strict sign changes.

\section{Keeping one enclosed pole on the moving ovals}

For the lower bound we lift unit-circle traces while keeping one pole
inside each nearby oval. For an integer \(b\ge2\) put
\(v=Y-X^b,\ H=X^2+v^2,\ Z=X+\ii v\). On \(H=h>0\) the real oval is
\(|Z|=\sqrt h\), and \(Z\in\C^*\) parametrizes the complex fiber by
\[
 X=(Z+h/Z)/2,\qquad v=(Z-h/Z)/(2\ii).
\]
The completed fiber is \(\mathbb P^1_Z\). Both \(Z=0\) and \(Z=\infty\)
are points at infinity of the affine fiber. We count poles in
\(|Z|\le\sqrt h\), including its center. A denominator zero canceled at
the center on \(H=1\) can move into the affine fiber on a nearby level.
The \emph{flat degree} of \(L\) is \(\deg_{X,v} L(X,X^b+v)\), holding
any auxiliary parameter \(t\) fixed. It bounds the absolute values of the
Laurent exponents on the fiber. We choose \(L\) linearly so that
\(L|_{H=1}=\sum_{j=-m}^m c_j(t)Z^j\) for the given Laurent polynomial.
Both physical bounds below concern \(\deg_{X,Y} L\).

\begin{lemma}\label{le:lift}
Every Laurent polynomial supported in \([-m,m]\) on \(|Z|=1\) has a
representative \(L(X,Y)\) of degree at most \(3b+\lfloor m/b\rfloor\)
such that \(L(X,X^b+v)\) has total degree at most \(m\) in \(X,v\).
The lift is linear and preserves polynomial dependence on the parameter
\(t\). For \(m\ge1\) its physical degree is at most
\(2b-2+\max\{\lfloor m/b\rfloor,\, b+\lfloor(m-1)/b\rfloor\}\).
\end{lemma}
\begin{proof}
Write the given trace as \(\sum_{j=-m}^m c_j Z^j\).
Using \(Z^{-1}=X-\ii v\) and \(v^2=1-X^2\) on \(H=1\) gives
\(f(X)+vg(X)\) with degrees at most \(m,m-1\). For each
\(X^j\) in these two polynomials reduce the \(X\)-exponent using
\[
 X^{2b}=2YX^b-Y^2-X^2+1\qquad(H=1).
\]
The substitution decreases the \(X\)-exponent and never increases
the weight \(i+bq\) of \(X^iY^q\). Every resulting monomial satisfies
\(i<2b,\ i+bq\le j\). Its physical degree is bounded by
\[
 i+q=\lfloor(i+bq)/b\rfloor+i-\lfloor i/b\rfloor
       \le\lfloor j/b\rfloor+2b-2 .
\]
Substituting \(Y=X^b+v\) gives flat degree at most \(j\) on the entire plane.
Multiplying the lifted \(g\) by \(v=Y-X^b\) adds \(b\) to its physical
degree bound and one to its flat degree bound.
\end{proof}

\begin{figure}[ht]
\centering\includegraphics[width=\linewidth]{build/lift.pdf}
\caption{Sheared ovals, the circle coordinate and the Laurent supports before and after shifting and clearing.}
\label{fig:lift}
\end{figure}

In Figure~\ref{fig:lift} the section \(Y=X^2,\ X>0\) maps to the positive
ray. The open point marks the puncture and the diamond illustrates an
interior pole at \(Z=\ii/2\). For an example of an extra pole after lifting,
take \(b=2\) and the differential \(A\,\dd Z/B\) with \(A=1\) and
\(B(Z)=(Z-\tfrac12)(Z-\tfrac32)(Z+2)=Z^3-\tfrac{13}{4}Z+\tfrac32\).
The lift just constructed represents \(Z^3\) by
\(4X^3-3X+\ii v(4X^2-1)\). On \(H=h\) this equals
\(Z^3+(h-1)(2Z+h/Z)\). Multiplying the unshifted denominator by \(Z\) gives
\[
 ZB(Z)+(h-1)(2Z^2+h).
\]
At \(h=1\) its zero at \(0\) is simple and cancels the cleared numerator
\(Z\). For \(h\ne1\) close to one that zero moves off \(0\), producing
a second pole inside \(|Z|=\sqrt h\) alongside the continuation of
\(1/2\). For an unshifted input of degree \(2m\) the flat-degree
estimate alone guarantees support in \([-2m,2m]\). Write
\(Z=\sqrt h\,\zeta\), so the oval is \(|\zeta|=1\). Clearing by
\(\zeta^{2m}\) inserts a zero at \(\zeta=0\) on the
reference fiber. Multiplying both inputs by
\(Z^{-m}\) first places them in \([-m,m]\) (Figure~\ref{fig:lift}).
Clearing by \(\zeta^m\) then restores the original denominator, with
its nonzero constant term. In the next proposition the marked root is the
unique zero of \(B(\,\cdot\,,t)\) in the open unit disk. After lifting we
need \(S\ne0\) on the real oval and \(V\ne0\) at the enclosed pole.

\begin{proposition}\label{pr:transfer}
Let \(A(Z,t),B(Z,t)\) be polynomials of \(Z\)-degree at most \(2m\)
and \(t\)-degree at most \(e\). For each \(t\) in a compact interval
\(J\), suppose the only zero of \(B(\,\cdot\,,t)\) in \(|Z|<1\) is simple,
\(B\) has no boundary zero, \(B(0,t)\ne0\), and \(A\) is nonzero at
the marked root. For every
sufficiently small \(\eta>0\) there are physical polynomials \(T,S\)
of degrees at most
\[
 d=3b+\lfloor m/b\rfloor+2be ,
\]
such that on \(h=1+\eta t,\ t\in J\), the physical differential
\(T\,\dd Z/S\) has exactly
one simple pole inside the oval in the \(Z\)-sphere. Its residue tends
in \(C^1(J)\) to that of \(A\,\dd Z/B\) as \(\eta\downarrow0\).
The coefficients of \(T,S\) depend on \(\eta\).
\end{proposition}
\begin{proof}
We lift both shifted traces \(Z^{-m}A,Z^{-m}B\) by Lemma~\ref{le:lift},
keeping \(t\) independent. Substituting \(t=(H-1)/\eta\) adds at most
\(2be\) to the degree. On each fiber we set \(Z=\sqrt h\,\zeta\) and use
\[
 X=\tfrac{\sqrt h}{2}(\zeta+\zeta^{-1}),\qquad
 v=\tfrac{\sqrt h}{2\ii}(\zeta-\zeta^{-1}).
\]
By the flat degree bound the cleared restrictions
\begin{equation}\label{eq:cleared}
 A_\eta=\zeta^m T|_{H=1+\eta t},\qquad B_\eta=\zeta^m S|_{H=1+\eta t}
\end{equation}
are polynomials in \(\zeta\) of degree at most \(2m\). On this fiber
\((H-1)/\eta=t\) for \(\eta>0\), leaving coefficients polynomial in
\(t,\sqrt{1+\eta t}\) and thus analytic near \(J\times\{0\}\).
At \(\eta=0\) they are exactly \(A,B\). Since
\(\min_{t\in J,\,|\zeta|=1}|B(\zeta,t)|>0\), by uniform convergence and Rouch\'e's theorem \(B_\eta\) has one simple zero inside the circle for each
\(t\in J\). Also \(B_\eta(0,t)\ne0\) by compactness, so the form extends
holomorphically at the puncture. By the implicit function theorem the unique
interior root \(\zeta_\eta\) varies analytically near \(J\times\{0\}\), and
\(A_\eta\) stays nonzero at this root. For each such \(\eta>0\),
\[
 \res_{Z=\sqrt h\,\zeta_\eta}\frac{T\,\dd Z}{S}
 =\sqrt h\,\frac{A_\eta(\zeta_\eta,t)}{\partial_\zeta B_\eta(\zeta_\eta,t)} .
\]
At \(\eta=0\) the quotient is the residue of \(A\,\dd Z/B\), with
\(C^1(J)\) convergence by analyticity. In physical coordinates
\((H_Y\partial_X-H_X\partial_Y)Z=-2\ii Z\).
It follows that \(V=-2\ii\zeta\,\partial_\zeta S
=-2\ii\zeta^{1-m}\partial_\zeta B_\eta\ne0\) at the marked root.
\end{proof}

\section{Oscillation of one inverse branch}

For Proposition~\ref{pr:transfer} we seek a pencil \(\mathcal P(w,t)\)
with a single simple root \(a(t)\) inside \(|w-2\ii|=R\), where
\(0<R<2\) is rational and \(\mathcal P(2\ii,t)\ne0\).
The residue of \(w^N\mathcal P_w\,\dd w/\mathcal P\) is then \(a(t)^N\).
We seek many simple zeros of \(\re(\mu a(t)^N)\) for one fixed \(\mu\ne0\).

\begin{lemma}\label{le:core}
For each \(n\ge2\) there is an affine polynomial pencil
\(\mathcal P(w,t)\) of \(w\)-degree \(\ell=2n\), with rational
coefficients, and a compact connected interval \(J\) with a simple root
branch \(a(t)\) in the upper half-plane. One circle encloses it and excludes
every other root on \(J\). For each \(N\ge1\), one \(\mu\in\mathbb Q(\ii)
\setminus\{0\}\) gives at least
\[
 (n-1)\max\{0,\lfloor N/(64\pi)\rfloor-1\}
 \label{eq:number}\tag{4.1}
\]
distinct simple interior zeros of \(\re(\mu a(t)^N)\).
\end{lemma}
\begin{proof}
Take \(r_j=16^{j-n}\), \(\alpha_j=(-1)^j/32\), for \(1\le j\le n\),
and set
\[
 g(w)=\sum_j\left(\frac{(1+\alpha_j)r_j}{w-r_j}
                 -\frac{(1-\alpha_j)r_j}{w+r_j}\right).
\]
For real \(s\), the poles separate real roots of \(g(w)=s\). To construct the upper
branch we first seek a point at each height with \(g(w)\) real, then use its
level \(s\) as parameter. Near \(y=r_j\) the \(j\)-th pair dominates \(\im g\) on the
imaginary axis, with alternating asymmetry (Figure~\ref{fig:branch}).

\begin{figure}[ht]
\centering\includegraphics[width=\linewidth]{build/branch.pdf}
\caption{The enclosing circles for \(n=2\) (full arc and detail) and the alternating offsets \(\re a/\im a\) at heights \(r_j\) for \(n=4\).}
\label{fig:branch}
\end{figure}

Every gap between consecutive positive poles, and every gap between
consecutive negative poles, contains a solution of \(g(w)=s\) for
every real \(s\), by the signs at its ends. These give \(2n-2\)
distinct real roots. To find the other pair, put \(w=y(u+\ii)\),
\(r_1\le y\le1\). For each \(j\) write \(v_j=r_j/y,\ B_j=1+v_j^2,\)
\(w_j=v_j/B_j\). The \(j\)-th pair in \(g\) combines to
\(2v_j(v_j+\alpha_j(u+\ii))/((u+\ii)^2-v_j^2)\).
The squared modulus of its denominator is \(B_j^2(1+e_j)\), giving
\[
 F(u,y)=-\tfrac12\im g(y(u+\ii))=
 \sum_j\frac{2u w_j^2+\alpha_j w_j(1+u^2/B_j)}{1+e_j},
 \qquad e_j=\frac{2(1-v_j^2)u^2+u^4}{B_j^2}.
\]
For a unique zero with \(|u|<1/8\) at each height it suffices to prove
\(F_u>0\) in the strip and \(F(-1/8,y)<0<F(1/8,y)\). On \(|u|\le1/8\), use \(|1-v_j^2|\le B_j\) to obtain
\(|e_j|\le2u^2+u^4<1/16\) and
\(|\partial_u e_j|\le4|u|+4|u|^3<9/16\).
Differentiating the two factors in the summand gives
\[
 \frac34<\partial_u\frac{u}{1+e_j}
 =\frac{1+e_j-u\partial_u e_j}{(1+e_j)^2}<\frac32,\qquad
 \left|\partial_u\frac{1+u^2/B_j}{1+e_j}\right|
 \le \frac14\frac{16}{15}+\frac{65}{64}\frac9{16}
       \left(\frac{16}{15}\right)^2<1 .
\]

The \(\alpha_j\)-terms in \(F_u\) contribute at most \(\sum w_j/32\)
in absolute value. To compare this with the positive contribution
\(>(3/2)\sum w_j^2\), we show \(\sum w_j<5\sum w_j^2\).
Between adjacent radii put \(\sigma=r_j/y,\ d=y/r_{j+1}\), so \(\sigma d=1/16\).
The two adjacent weights sum to
\[
 W=\frac{(\sigma+d)(1+\sigma d)}{(1-\sigma d)^2+(\sigma+d)^2}\ \ge\ 8/17 .
\]
The minimum on \(1/2\le \sigma+d\le17/16\) occurs at an endpoint.
Since \(v/(1+v^2)\le\min(v,1/v)\), the tails are bounded by
\((\sigma+d)\sum_{k\ge1}16^{-k}=(\sigma+d)/15\).
Since \(\sigma,d\le1\), we have \(\sigma+d\le2W\), and
\(w_j^2+w_{j+1}^2\ge W^2/2\). Hence
\(\sum_k w_k\le17W/15<5W^2/2\le5\sum_k w_k^2\).
The derivative bounds now give
\[
 (3/2-5/32)\sum w_j^2 < F_u < (3+5/32)\sum w_j^2 .
\]
At \(u=\pm1/8\), the terms \(2u w_j^2/(1+e_j)\) have the same sign.
Their sum has magnitude at least \((1/4)(16/17)\sum w_j^2\), whereas the
\(\alpha_j\)-terms contribute at most \((5/32)(65/64)(16/15)\sum w_j^2\),
which is strictly smaller.
There is a unique analytic root \(u(y)\) in the strip. At \(y=r_j\)
the central weight is \(1/2\), the others sum to at most \(2/15\),
and the squares sum to at most \(1/4+2/255\). Thus \(F(0,r_j)\)
has sign \(\alpha_j\) and absolute value \(>1/96\). Since \(0<F_u<1\)
at this height, \(u(r_j)\) has the opposite sign and \(|u(r_j)|>1/96\).

Along this graph \(s(y)=g(y(u(y)+\ii))\) is real and strictly increasing.
Write \(g=G_1+\ii G_2\), \(x(y)=yu(y)\). Since
\((G_2)_x=-2F_u/y<0\), differentiating \(G_2(x(y),y)=0\) gives
\(x'=-(G_2)_y/(G_2)_x\). The Cauchy--Riemann equations now give
\[
 s'=(G_1)_x x'+(G_1)_y
    =-\big((G_2)_y^2+(G_2)_x^2\big)/(G_2)_x>0 .
\]
Put \(D_g=\prod_j(w^2-r_j^2)\). The \(2n-2\) distinct gap roots and
the conjugate pair exhaust the degree of \(D_g(g-s)\), which is at most \(2n\).
They are therefore simple. At \(s=0\) the numerator \(D_g g\) would have
these \(2n\) roots despite having degree at most \(2n-1\).
Thus \(t=-1/s(y)\) is a regular increasing coordinate with compact image \(J\).
The pencil \(\mathcal P(w,t)=-D_g(w)-tD_g(w)g(w)\) has leading coefficient
\(-1\) in \(w\) and no fixed root since the pole residues are nonzero. For the upper root
\(|a-2\ii|^2=4-4y+(1+u^2)y^2<4\). Since \(y\le1\) and all other roots
are real or in the lower half-plane, \(\mathcal P(2\ii,t)\ne0\) on \(J\).
This center will correspond to \(Z=0\) in the circle coordinate.
Choose rational \(R\) strictly between \(\max_J|a-2\ii|\) and \(2\).
The circle of center \(2\ii\) and radius \(R\) separates the marked
root from all real roots and its lower conjugate. For \(n=2\),
Figure~\ref{fig:branch} shows the full arc inside the solid circle
(\(R=63/32\)) and the part near \(w=\ii/4\) inside the dashed circle
(\(R=15/8\)) used in §\ref{sec:finite}. Crosses mark the poles of \(g\),
open circles the real roots at \(t=1/2\).

At the sample points \(t_j=-1/s(r_j)\) the alternating offsets \(u(r_j)\) give
\(|\theta(t_{j+1})-\theta(t_j)|>2\arctan(1/96)>1/64\), where
\(\theta(t)=\arg a(t)\in(0,\pi)\). This argument is analytic
past the compact endpoints. Its derivative has finitely many zeros
on \(J\) since \(\theta\) is nonconstant. Choose \(\mu\in\mathbb Q(\ii)\setminus\{0\}\)
so that \(N\theta(t)+\arg\mu\notin\pi(\mathbb Z+\tfrac12)\) at the sample
points and critical points. Only finitely many directions are excluded. On
each \((t_j,t_{j+1})\) the range of \(N\theta+\arg\mu\) thus contains at least
\(\max\{0,\lfloor N/(64\pi)\rfloor-1\}\) distinct levels of the form
\((k+1/2)\pi\). Each yields a simple zero of \(\re(\mu a^N)\), since
\(\theta'\ne0\) at the crossing and \(a\ne0\).
\end{proof}

We now bound the total order of isolated zeros of \(\re q-c\) on a regular
inverse arc of \(f=-1/g\), with \(q(w)=\mu w^N\).
The equations \(f(w)=f^\#(w')\) and
\(q(w)+q^\#(w')=2c\) have bidegrees \((2n,2n)\) and \((N,N)\) in
\(\mathbb P^1\times\mathbb P^1\). On the arc \(t=f(w)\) is a local coordinate
on the first curve. At finite \(q\), each zero has its order as intersection
multiplicity with the second curve. Discarding common components bounds the count by
\(2\deg f\deg q=4nN\), matching the order of \eqref{eq:number} for large
\(N\). M\"obius maps take \(\im f=0\) and \(\re q=c\) to unit circles. For two nonconstant rational functions
of degrees \(d_1,d_2\), Orevkov and Pakovich give the sharp bound \(2d_1d_2\)
on distinct common points of their full unit-modulus sets when the intersection
is finite \cite[Theorem~1.1]{OP}.

For an input-dependent evaluation \(q(w)=(A/B)(w,f(w))\), suppose
\(\deg f=\ell\), \(A,B\) have bidegree at most \((s,e)\), and
\(B(w,f(w))\not\equiv0\). Clearing the denominator of \(f\) to power \(e\)
gives \(\deg q\le s+\ell e\), hence the bound \(2\ell(s+\ell e)\) on the
total order of isolated zeros along the regular arc.

\section{Physical degree and simultaneous cycles}

To realize the zeros as cycles, take the pencil \(\mathcal P=-D_g-tD_g g\)
and separating circle constructed in Lemma~\ref{le:core}, with
\(\max_J|a-2\ii|<R<2\) and \(R\) rational. In Proposition~\ref{pr:transfer} set \(w=2\ii+RZ\) and take
\[
 B=\mathcal P(w,t),\qquad A=R w^N\mathcal P_w(w,t).
\]
Thus \(B(0,t)=\mathcal P(2\ii,t)\ne0\). At the enclosed root
\(Z=(a(t)-2\ii)/R\) we have \(B_Z=R\mathcal P_w\), so the limiting residue is
\(A/B_Z=a(t)^N\ne0\). For \(D\ge28\) choose
\[
 b=\lfloor D/14\rfloor,\quad n=\lfloor b^2/2\rfloor,\quad
 N=m=b^2,\quad e=1.
\]
Both \(Z\)-degrees are at most \(2m\), since \(\ell=2n\le b^2\)
and \(N+\ell-1<2m\).
Simplicity, strict separation and compactness preserve the root conditions
on a compact \(\widetilde J\) with \(J\subset\operatorname{int}\widetilde J\).
Proposition~\ref{pr:transfer} on \(\widetilde J\) gives \(\deg T,\deg S\le3b+\lfloor m/b\rfloor+2be=6b\).
For small \(\eta>0\), \(B_\eta=\zeta^mS\) in \eqref{eq:cleared} is nonzero
on \(|\zeta|=1\). Its unique interior zero \(\zeta_\eta\ne0\) is simple and
\(A_\eta(\zeta_\eta,t)\ne0\). Enclose the selected zeros of \(\re(\mu a^N)\)
in disjoint closed subintervals of \(J\) with opposite endpoint signs and
derivative bounded away from zero. By \(C^1(\widetilde J)\) convergence,
for one small rational \(\eta>0\) the real part of the residue of \(\mu T\,\dd Z/S\) at \(Z=\sqrt h\,\zeta_\eta\)
has the same endpoint and derivative signs on every subinterval.
Set \(I=1+\eta J\). At the marked root \(Z=\sqrt h\,\zeta_\eta\ne0\),
so \(X=(Z+h/Z)/2\) and \(Y=X^b+(Z-h/Z)/(2\ii)\) are finite,
and the tangent calculation in the proof of Proposition~\ref{pr:transfer}
gives \(V=-2\ii\zeta_\eta^{1-m}\partial_\zeta B_\eta(\zeta_\eta,t)\ne0\).
Thus \eqref{eq:mark} holds on the connected open interval
\(1+\eta\,\operatorname{int}\widetilde J\) containing \(I\).

Since \(SS^\#=|S|^2\) on the real plane, we use the field
\((-G,E)\) annihilated by
\begin{equation}\label{eq:field}
 E\,\dd X+G\,\dd Y=
 |S|^2\,\dd H-\epsilon\,\im(\mu T S^\#\,\dd Z)
                   +\epsilon^2 X^D\,\dd X .
\end{equation}
Here \(\im\omega=(\omega-\omega^\#)/(2\ii)\) on the two coefficients in
\(\dd X,\dd Y\), and \(S^\#=\bar S\) at real \(X,Y\). On the real ovals with
\(h\in I\), \(S\) has no zero, so \(|S|^2\) has a positive minimum.
At \(\epsilon=0\) this factor multiplies the Hamiltonian field:
\(\dot X=-2|S|^2v,\ \dot v=2|S|^2X\), hence
\(\dot Z=2\ii|S|^2 Z\). Write \(Z=\sqrt h\,e^{\ii\theta}\). Substitution of
\(\dd Z=Z\,\dd h/(2h)+\ii Z\,\dd\theta\) and
\(\dd X=X\,\dd h/(2h)-v\,\dd\theta\) in \eqref{eq:field} gives
\begin{align}
 K_\epsilon&=|S|^2-\epsilon\,\im(\mu T\bar S Z)/(2h)
                          +\epsilon^2X^{D+1}/(2h),\nonumber\\
 \dot\theta&=2K_\epsilon,\qquad
 \frac{\dd h}{\dd\theta}=\epsilon\,
       \frac{\re(\mu T\bar S Z)+\epsilon X^D v}{K_\epsilon}.
 \label{eq:angle}
\end{align}
Indeed \(\dd X\wedge\dd Y=\tfrac12\,\dd h\wedge\dd\theta\), and
\(K_\epsilon\) is the coefficient of \(\dd h\) in \eqref{eq:field}.
On a compact annulus over a slightly larger interval, \(\min|S|>0\). There
\(K_\epsilon>0\) for small \(\epsilon\). One positive turn from the section
\(\Sigma=\{Y=X^b,\ X>0\}\) therefore gives the first return.
Divide the equation for \(\dd h/\dd\theta\) in \eqref{eq:angle} by \(\epsilon\) and
integrate over that turn. By analytic dependence the limit is the
integral along the unperturbed oval, where \(\dd Z=\ii Z\,\dd\theta\). Thus
\[
 M(h)=\int_0^{2\pi}\re(\mu TZ/S)\,\dd\theta
     =\im\oint_{H=h}\mu T\,\dd Z/S
     =2\pi\re\bigl(\mu\,\res_{z(h)} T\,\dd Z/S\bigr).
\]
The coefficients of \(T\,\dd Z\) in Definition~\ref{def:class} are
\((P,Q)=(T(1-\ii bX^{b-1}),\ii T)\), of degree at most \(7b-1\). In \eqref{eq:field}
the first two summands have coefficient degrees at most \(14b-1\) and
\(13b-1\), respectively. Since \(\deg H=2b\le D+1\), these degrees satisfy Definition~\ref{def:class}. The term \(\epsilon^2X^D\,\dd X\)
fixes the field degree at \(D\) for every \(\epsilon\ne0\).

The residue identity and the derivative bound on each bracket give a
simple zero \(h_j\) in the energy coordinate \(h=1+\eta t\).
Applying the implicit function theorem to the displacement divided by
\(\epsilon\) gives a fixed point \(h_j+O(\epsilon)\). Its multiplier is
\(1+\epsilon M'(h_j)+O(\epsilon^2)\), positive and different from one.
For every positive \(\epsilon\) below the least of these finitely many
thresholds the fixed points lie in disjoint annular neighborhoods. The shear is a global
diffeomorphism, so \(\{H\le h\}\) is a topological disk. Each orbit winds
once in its own annular neighborhood of a disk boundary, so their interiors
are strictly nested. The count in \eqref{eq:number} becomes
\[
 L(D)=(\lfloor b^2/2\rfloor-1)
       \max\{0,\lfloor b^2/(64\pi)\rfloor-1\},\qquad
 \lim_{D\to\infty} L(D)/D^4=K=\frac1{128\pi\,14^4}.
\]
The first positive count is \(L(294)=219\) at \(b=21\), and \(c_0=K/2\)
suffices for all large \(D\). Rational \(R,\eta\) give
\(S,T\in\mathbb Q(\ii)[X,Y]\), so \(\mu\in\mathbb Q(\ii)\) gives
\(E,G\in\mathbb Q[X,Y,\epsilon]\) in \eqref{eq:field}.
The genuine examples give both lower bounds in Theorem~\ref{th:main}.

\section{A finite certificate at degree 24}\label{sec:finite}

Below the threshold \(D=294\) for \(L(D)>0\), take the degree-24 family
\eqref{eq:field} with
\[
 b=n=2,\quad N=9,\quad m=6,\quad e=1,\quad
 \mu=1,\quad R=15/8,\quad \eta=2^{-200},\quad \epsilon=2^{-750}.
\]
For \(h=1+\eta(1/2+u)\), \(|u|\le2^{-68}\), the first return has exactly one
fixed point, which is attracting. We use exact polynomials and outward-rounded
420-bit balls.\footnote{\href{https://github.com/h-lu/single-residue-quartic/blob/2ebf9f1dc77aabd19a17ff2c3f3bcefe58f1a434/check.py}{\texttt{check.py}}, Git blob
\texttt{b65393307bd1c42bdef7c77d7e4d2f3d7009e446}.}
Here \(t=1/2+u\) and \(b=2\) replaces \(\lfloor D/14\rfloor\).
With \(d=13\) from Proposition~\ref{pr:transfer}, \(|S|^2\dd H\) has degree at most \(2d+2b-1=29\). In Lemma~\ref{le:lift} the lift degrees for \(f+vg\) are
at most \(2+\lfloor6/2\rfloor=5\) and \(2+2+\lfloor5/2\rfloor=6\).
Substitution adds at most four. Exact expansion gives \(\deg S=\deg T=10\).
The first two terms of \eqref{eq:field} have degrees at most \(23,21\), the last exactly \(24\).

With \(w=2\ii+RZ\) as in §5, the reference denominator at \(h=1\) and
independent \(t=1/2\) is
\(B_0(Z)=\mathcal P(w,1/2)=-(16w^2+1)(512w^2+15w-32)/8192\).
The root \(w=\ii/4\) corresponds to \(Z=-14\ii/15\).
In \(w\), its distance from \(2\ii\) is \(7/4\). The radius \(15/8\) encloses the
nearby branch, while height \(1/16\) on the full arc lies at distance
at least \(31/16\). On the real bracket \(|Z|=\sqrt h\) maps to
\(|w-2\ii|=R\sqrt h\in(15/8,19/10)\). This circle encloses the reference
root \(w=\ii/4\) and excludes \(-\ii/4\) and both real roots. All four distances
to it exceed \(1/10\). The leading coefficient \(-1\) in \(w\) gives
\(|B_0(Z)|>10^{-4}\) on \(|Z|=\sqrt h\).

For the coefficient comparison in \(Z\), write \(F=\sum c_{ij}Z^iu^j\) and
\(\|F\|_r=\sum_{i,j}(|\re c_{ij}|+|\im c_{ij}|)(9/8)^i r^j\),
which bounds \(|F|\) for \(|Z|\le9/8,\ |u|\le r\). On the physical fibers put
\(A_f=Z^m T|_{H=h},\ B_f=Z^m S|_{H=h}\).
The exact coefficient sum gives \(\|B_f-B_0\|_{2^{-68}}<10^{-4}\).
Since \(\sqrt h<9/8\), by Rouch\'e's theorem \(B_f\) has one simple enclosed zero \(Z(t)\), and \(|B_0(0)|>1\) excludes \(Z(t)=0\).

With \(Z\) unscaled, the residue is \(R_f=A_f/(B_f)_Z\) at the root.
Evaluating \(T\,\dd Z\) and \(\dd S\) on the fiber tangent as in §2 gives
\[
 Z^m U=-2\ii Z A_f,\qquad
 Z^m V=-2\ii\big(Z(B_f)_Z-mB_f\big).
\]
Exact differentiation checks both identities in \(X,Y\).
At each endpoint and at \(u=0\), eight midpoint Newton steps from
\(-14\ii/15\) give a center \(Z_c\). For \(B_f(Z_c+\xi,u)=\sum b_k(u)\xi^k\)
the certificate checks
\[
 |b_0|+\sum_{k\ge2}|b_k|\rho^k<|b_1|\rho,
 \qquad \rho<|Z_c|<1-\rho .
\]
Each endpoint disk uses its own \(u=\pm2^{-68}\) and \(\rho=2^{-140}\).
With \(Z_c\) fixed at the \(u=0\) center and \(\rho=2^{-50}\), ball evaluation
of every \(b_k(u)\) over \([-2^{-68},2^{-68}]\) certifies one disk for the whole bracket.
There \(|R_f|>0\), with \(\re R_f>2^{-86}\) on the left and \(\re R_f<-2^{-86}\) on the right.
Differentiating \(A_f/(B_f)_Z\) with \(Z'=-(B_f)_t/(B_f)_Z\) gives
\(-1/40000<(\re R_f)'(t)<-1/100000\) throughout the bracket.

For the actual return, \(\lambda=\epsilon/\eta\) rescales \eqref{eq:angle} to
\(\dd t/\dd\theta=\lambda\Phi_\epsilon\), where
\(\Phi_\epsilon=(\re(T\bar S Z)+\epsilon X^Dv)/K_\epsilon\).
Cauchy estimates in \(\lambda\) and \(u\) bound the displacement error and its input derivative.
For real \(\theta\), extend \(X=\sqrt h\cos\theta,\ v=\sqrt h\sin\theta\)
in \(u\) using the positive square root at real \(h\).
Reflection \(F^\#(u)=\overline{F(\bar u)}\) then conjugates the coefficients
of \(T,S\) and gives \(Z^\#=\sqrt h\,e^{-\ii\theta}\). The real and imaginary
parts extend as \((F+F^\#)/2\) and \((F-F^\#)/(2\ii)\). For \(|u|\le r=2^{-32}\),
\(1-\eta<|h|<1+\eta\). Thus \(7/8<|Z|<9/8\) for the coefficient bounds.
For root separation we use
\(37/20<R\sqrt{1-\eta}<|w-2\ii|=R\sqrt{|h|}<R\sqrt{1+\eta}<19/10\).
Every such \(w\) is more than \(1/10\) from every reference root,
so \(|B_0|>10^{-4}\).
The finite coefficient tests give
\[
 \frac{10^{-4}-\|B_f-B_0\|_r}{(9/8)^m}>2^{-20},\qquad
 \frac{\max\{\|B_f\|_r,\|A_f\|_r\}}{(7/8)^m}<2^{40}.
\]
Dividing by \(Z^m\) gives \(2^{-20}<|S|<2^{40}\) and \(|T|<2^{40}\).
The same bounds hold for \(S^\#,T^\#\) by reflection.
For \(|\lambda|\le2^{-180}\) we have
\(|\epsilon|<2^{-140}\). Since \(|Z|,|Z^\#|,|X|,|v|<2\) and
\(|1/(2h)|<1\), the change of \(K_\epsilon\) from \(SS^\#\) is bounded by
\(2^{-140}2^{81}+2^{-280}2^{25}<2^{-41}\).
Thus \(|K_\epsilon|>2^{-41}\), \(K_\epsilon>0\) on real inputs,
and \(|\Phi_\epsilon|<2^{130}\).

Since \(2\pi\,2^{-180}2^{130}<2^{-33}\), solutions from \(|u|\le2^{-33}\)
stay in \(|u|<2^{-32}\) for one turn. The normalized displacement
\(D_\lambda=\Delta t/(2\pi\lambda)\) extends holomorphically across \(\lambda=0\),
with \(|D_\lambda|\le2^{130}\) and \(D_0(u)=\re R_f\) for real \(u\).
At \(\lambda=2^{-550}\), Cauchy's coefficient bounds at radius \(2^{-180}\) give
\[
 |D_\lambda(u)-D_0(u)|\le
    \frac{2^{130}2^{-550}}{2^{-180}-2^{-550}}<2^{-239}.
\]
Every real bracket point has a \(2^{-34}\)-disk in \(|u|<2^{-33}\), so
\(\left|\partial_u[D_\lambda(u)-D_0(u)]\right|<2^{-205}\) by Cauchy's estimate.
Thus \(D_\lambda\) decreases strictly from positive to negative and its
unique zero has multiplier \(1+2\pi\lambda D_\lambda'\in(0,1)\).
Since \(\dot\theta=2K_\epsilon>0\), this is the first return.

\section{What positive regularization preserves}
In the general family \eqref{eq:field}, every real zero of \(S\) is an equilibrium
at \(\epsilon=0\). Increasing \(\theta\) orients the common boundary of the fiber disk
\(|\zeta|\le1\) in the completed sphere and the real disk \(\{H\le h\}\).
Since \(\zeta^m S\) has one interior zero, \(S\) has winding \(1-m\) on \(|\zeta|=1\).
For \(m>1\) it vanishes inside the real disk, where the oval is contractible.
Replacing \(|S|^2\) in \eqref{eq:field} by \(|S|^2+\delta\), \(\delta>0\),
gives a globally positive Hamiltonian multiplier of the same degree.
The first variation is \(M_\delta(h)=\im\oint_{H=h}\mu T\bar S\,\dd Z/(|S|^2+\delta)\).
Since \(\min |S|>0\) on the annulus, the integrand and its energy derivative
converge uniformly. Thus \(M_\delta\to M\) in \(C^1(I)\). For small
\(\delta>0\) each bracket from §5 retains its endpoint signs and derivative
sign, hence a unique simple zero \(h_j(\delta)\to h_j\). For fixed such
\(\delta\) the hyperbolic cycles persist for all sufficiently small \(\epsilon>0\).

Fix a fiber. In \eqref{eq:cleared} write \(A=A_\eta,\ B=B_\eta\),
\(d=\deg B\) and \(B^*(\zeta)=\zeta^d\overline{B(1/\bar\zeta)}\).
On \(|\zeta|=1\), \(S=\zeta^{-m}B\) gives \(\bar S=\zeta^{m-d}B^*\).
Using \(T=\zeta^{-m}A\), we obtain \(M_\delta\) as the imaginary part of the integral of
\[
 \sqrt h\,\mu\,\frac{A B^*}{B B^*+\delta\zeta^d}\,\dd\zeta .
\]
At \(\delta=0\) the factor \(B^*\), with its \(d-1\) interior zeros, cancels.
For \(\delta>0\) the denominator is \(\zeta^d(|B|^2+\delta)\) on the circle,
so its winding counts \(d\) interior zeros with multiplicity. It is nonzero at \(0\) and at every root of \(B^*\), so \(B^*\) cancels none of its zeros. On this fiber a nonzero root
of \(A\) can cancel a pole for at most one \(\delta\). Thus for all but
finitely many \(\delta>0\) this differential has \(d\) interior poles
with multiplicity. Here \(d\ge2n\) for small \(\eta\), since the coefficient
of \(\zeta^{2n}\) tends uniformly to \(-R^{2n}\). This pole count leaves open whether another differential represents
\(M_\delta\) as in \eqref{eq:exact}.

Regularization can move a single pole and change the value at a zero
of \(M\). For \(H=|Z|^2,\ S=Z-1/2,\ T=S+H-1+\ii\) and \(\mu=1\), the
first variation near \(h=1\) is \(2\pi(h-1)\). Fix \(h=1\) and set \(\delta=1/4\).
The cleared denominator is proportional to \(Z^2-3Z+1\), and its inner
pole moves from \(1/2\) to \((3-\sqrt5)/2\). In the regularized integral
the term from \(\ii\bar S\) is odd under \(\theta\mapsto2\pi-\theta\).
Using \(\int_0^{2\pi}(3/2-\cos\theta)^{-1}\,\dd\theta=4\pi/\sqrt5\)
for the remaining term gives
\(\int_{H=1}\im(T\bar S\,\dd Z)/(|S|^2+\delta)=-(\pi/2)(3/\sqrt5-1)\ne0\).

\enlargethispage{2\baselineskip}
The regularized integral can receive contributions from several poles on a
fixed energy level. If at most \(K\) poles contribute at each level of an
energy interval, how does the sharp bound on the number of isolated zeros
of the first variation over that interval depend on \(D\) and \(K\)?

\section*{AI use declaration}
OpenAI GPT-6.2 was used in preparing this manuscript. The author reviewed the output and takes responsibility for the final text.

\end{document}